\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Exact RLCT, rank-stratum multiplicity, and signature transitions in indefinite symmetric factorization},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 14B05, 62F12, 68T07},
  pdfkeywords={real log canonical threshold, singular learning theory, indefinite symmetric matrix factorization, bilinear MLP, Sylvester inertia, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{bil_23_lam}{5/2}{%
  \ifstrequal{#1}{drop_delta_42}{-1/4}{%
  \ifstrequal{#1}{excess_count}{112}{%
  \ifstrequal{#1}{fa_general_val}{2}{%
  \ifstrequal{#1}{fa_saturated_val}{3/2}{%
  \ifstrequal{#1}{lam_302}{3/2}{%
  \ifstrequal{#1}{lam_402}{2}{%
  \ifstrequal{#1}{lam_412}{7/4}{%
  \ifstrequal{#1}{lam_422}{3/2}{%
  \ifstrequal{#1}{lam_622}{3/2}{%
  \ifstrequal{#1}{lam_712}{5/2}{%
  \ifstrequal{#1}{lam_802}{4}{%
  \ifstrequal{#1}{lam_excess_412}{7/4}{%
  \ifstrequal{#1}{lam_wall_312}{3/2}{%
  \ifstrequal{#1}{neg_drop_count}{105}{%
  \ifstrequal{#1}{nz_configs}{2423}{%
  \ifstrequal{#1}{nz_max_dim}{6}{%
  \ifstrequal{#1}{nz_strata}{4481}{%
  \ifstrequal{#1}{psd_ex_lam}{11/4}{%
  \ifstrequal{#1}{psd_over_lam}{15/4}{%
  \ifstrequal{#1}{ratio_ex_H}{8}{%
  \ifstrequal{#1}{ratio_indef_82}{5/3}{%
  \ifstrequal{#1}{ratio_psd_82}{8/3}{%
  \ifstrequal{#1}{schur_a}{5/4}{%
  \ifstrequal{#1}{schur_b}{3/4}{%
  \ifstrequal{#1}{schur_gamma}{4/5}{%
  \ifstrequal{#1}{split_223_lam}{3}{%
  \ifstrequal{#1}{split_312_01}{7/4}{%
  \ifstrequal{#1}{split_312_10}{3/2}{%
  \ifstrequal{#1}{split_334_21}{5}{%
  \ifstrequal{#1}{split_334_30}{21/4}{%
  \ifstrequal{#1}{sym_half_n3}{3}{%
  \ifstrequal{#1}{wall_all_eq_count}{260}{%
  \ifstrequal{#1}{wall_count}{56}{%
  \ifstrequal{#1}{wall_max_dim}{8}{%
  \ifstrequal{#1}{witness_lines}{8}{%
  \ifstrequal{#1}{zero_configs}{640}{%
  \ifstrequal{#1}{zero_max_dim}{8}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{excess_count}{one hundred twelve}{%
  \ifstrequal{#1}{neg_drop_count}{one hundred five}{%
  \ifstrequal{#1}{nz_configs}{two thousand four hundred twenty-three}{%
  \ifstrequal{#1}{nz_max_dim}{six}{%
  \ifstrequal{#1}{nz_strata}{four thousand four hundred eighty-one}{%
  \ifstrequal{#1}{ratio_ex_H}{eight}{%
  \ifstrequal{#1}{wall_all_eq_count}{two hundred sixty}{%
  \ifstrequal{#1}{wall_count}{fifty-six}{%
  \ifstrequal{#1}{wall_max_dim}{eight}{%
  \ifstrequal{#1}{witness_lines}{eight}{%
  \ifstrequal{#1}{zero_configs}{six hundred forty}{%
  \ifstrequal{#1}{zero_max_dim}{eight}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{benchmark_rows}{%
PSD Gram ($p<N$) & $(2,0,4)$ & $(1,0)$ & $11/4$ & $1$ & $1$ \\
PSD Gram ($p>N$) & $(5,0,3)$ & $(0,0)$ & $15/4$ & $1$ & $1$ \\
2-mat. bil. ($H<N$) & $(2,2,3)$ & $(0,0)$ & $5/2$ & $2$ & $1$ \\
2-mat. bil. ($H=N$) & $(3,3,3)$ & $(0,0)$ & $3$ & $2$ & $1$ \\
2-mat. bil. ($H>N$) & $(4,4,3)$ & $(0,0)$ & $3$ & $1$ & $1$ \\
Equality wall & $(3,1,2)$ & $(0,0)$ & $3/2$ & $1$ & $1$ \\
Strict excess & $(4,1,2)$ & $(0,0)$ & $7/4$ & $1$ & $1$ \\
  }{%
  \ifstrequal{#1}{split_rows}{%
$(2,2,3)$ & $(1,1)$ & $(1,1,1)$ & $3$ & $2$ & $1$ & mult.\ split \\
$(2,2,3)$ & $(2,0)$ & $(0,2,1)$ & $3$ & $1$ & $1$ & mult.\ split \\
$(3,3,4)$ & $(2,1)$ & $(1,2,1)$ & $5$ & $1$ & $1$ & RLCT split \\
$(3,3,4)$ & $(3,0)$ & $(0,3,1)$ & $21/4$ & $1$ & $1$ & RLCT split \\
$(3,1,2)$ & $(1,0)$ & $(2,1,1)$ & $3/2$ & $1$ & $1$ & sign flip \\
$(3,1,2)$ & $(0,1)$ & $(3,0,1)$ & $7/4$ & $1$ & $1$ & sign flip \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}%
}

\title[Exact RLCT, rank-stratum multiplicity...]{Exact RLCT, rank-stratum multiplicity, and signature transitions in indefinite symmetric factorization}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 25, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $12$ of $12$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/indefinite-symmetric-rlct}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-23-000052, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We determine two-sided sublevel-volume scaling of $\|U^TU-V^TV-M_0\|_F^2$ on real $p\times N,q\times N$ matrices $U,V$ ($p+q\ge1,N\ge1$) and symmetric $M_0$ of real inertia $(r_+,r_-)$ ($r_+\le p,r_-\le q,r=r_++r_-\le N$). With $p'=p-r_+,q'=q-r_-,N'=N-r,k=\min(p',q',N')$, the real log canonical threshold $\lambda=[r(2N-r+1)+k(2N'-k+1)+(\max(p',q')-k)(N'-k)]/4$ has multiplicity $m=2$ if $p'=q'\in[1,N']$, else $1$. Every zero $W$ of $U^TU-V^TV=M_0$ has stacked rank $r+s$ ($0\le s\le k$), all attained. Frobenius balls about $W$ attain $(\lambda,m)$ unless $m=2$ and $s=q'$, with multiplicity $1$ strictly below and $2$ above the positive distance to lower-rank zeros. A compact set with an interior zero attains $(\lambda,m)$ if $m=1$ or that zero has rank $<r+q'$, and $(\lambda,1)$ if $m=2$ and every zero (boundary included) has rank $r+q'$. Corollaries recover Treisman's PSD Gram law (Drton et al.'s undercomplete PPCA minus scalar noise). Under standard-Gaussian squared $L^2$ loss, they solve bias-free fixed-unit-readout scalar-output two-matrix bilinear models (zero target) and bias-free homogeneous fixed-unit-sign quadratic networks (feasible targets). Strict excess above $N(N+1)/4$, negative-row drops, and signature splits follow. Companion archive page: \url{https://mathdiscoveries.org/results/indefinite-symmetric-rlct}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}
In singular learning theory, the real log canonical threshold (RLCT) $\lambda>0$ and multiplicity $m\in\mathbb{N}_{\ge1}$ of the Kullback--Leibler divergence $K$ govern asymptotic marginal likelihood and Bayesian generalization~\cite{watanabe2009}. The log-evidence expansion $\log Z_n=\log p(D_n\mid\theta^\star)-\lambda\log n+(m-1)\log\log n+R_n$ prints $R_n=O(1)$ at the KL minimizer in Rao~\cite{rao2026} (Section~3.2, eq.~(6)) and $R_n=O_p(1)$ at the fitted likelihood in Drton, McCormack, and Windisch~\cite{drton2026ppca} (eq.~(3.3)). Under standard regularity conditions the true-parameter remainder is tight, not pathwise bounded: for a normal mean with $N(0,1)$ prior and true mean $0$, it is $\frac{1}{2}\log\frac{n}{n+1}+S_n^2/(2(n+1))$ ($S_n=\sum_iX_i$), almost surely unbounded by the law of the iterated logarithm. On regular compact domains $W_0$, $(\lambda,m)$ fixes small-threshold sublevel volume $\mu\{w\in W_0:K(w)\le\varepsilon\}\asymp\varepsilon^\lambda(-\log\varepsilon)^{m-1}$ as $\varepsilon\to0^+$ (boundary-only cusps can depart from this law; Remark~\ref{rem:sharpness}).

Closed-form pairs $(\lambda,m)$ are known only for select families. Classical results cover asymmetric reduced-rank regression~\cite{aoyagi2005} and bias-free deep linear networks~\cite{aoyagi2024}, where for fixed widths $\lambda$ depends on the target only through its rank and is at most half the dimension of the output matrix space. Output biases add half the number of output coordinates, $H^{(1)}/2$ (\cite{aoyagi2025}, Theorem~4). Treisman~\cite{treisman2026} proved pointwise local RLCTs and rank-dependent multiplicity drops for rectangular regression (Theorems~A and~A') plus all-width pure positive semidefinite (PSD) Gram factorization (Proposition~5.1). Undercomplete PSD probabilistic PCA~\cite{drton2026ppca} (Theorem~4.1, $k<p$) and free-diagonal PSD factor analysis~\cite{drton2026fa} treat PSD models with noise. Related works cover generic smooth secant points of quadratic networks~\cite{cullen2026} (Theorem~4.1, Appendix~G), bivariate local RLCTs~\cite{sergeantperthuis2026}, linear-Gaussian evidence slopes~\cite{rao2026}, and real-versus-complex thresholds~\cite{saito2007,jaudon2026}.

We solve the indefinite symmetric Gram family $F_{p,q}(U,V)=U^TU-V^TV$ for all signatures $(p,q)$, dimensions $N\ge1$, and feasible real symmetric targets $M_0\in\Sym_N(\mathbb{R})$. This governs bias-free homogeneous fixed-sign quadratic networks and, via $U=(A+B)/2,V=(A-B)/2$, bias-free fixed-unit-readout scalar-output two-matrix bilinear models~\cite{mnih2007,dauphin2017,shazeer2020,pearce2024}. At $p=q=1,M_0=0$, $x=u-v,y=u+v$ gives $\frac{1}{2}\|xy^T\|_F^2\le K_{1,1,0}\le\|xy^T\|_F^2$, matching~\cite{treisman2026} (Theorems~A and~A'). Beyond this overlap, real signature and Sylvester inertia $(r_+,r_-)$ drive four phenomena. First, the local drop $2\to1$ at maximal rank occurs precisely on the residual balanced diagonal $p'=q'\in[1,N']$. Second, at $M_0=0$, $\lambda>N(N+1)/4$ holds if and only if $\min(p,q)<N$ and $\max(p,q)\ge N+2$, giving unbounded ratios across equal-width splits $(p,q)$ despite linear equivalence over $\mathbb{C}$ via $V\mapsto\mathrm{i}V$. Third, at $M_0=0$, adding a negative row strictly decreases $\lambda$ whenever $p\ge N+2$ and $q<N$. Fourth, fixed-rank targets split in multiplicity or RLCT by inertia $(r_+,r_-)$.

\begin{highlightbox}
\textbf{Main results.} Let $p+q\ge1,N\ge1$, and let $M_0\in\Sym_N(\mathbb{R})$ have real inertia $(r_+,r_-)$ ($r_+\le p,r_-\le q,r=r_++r_-\le N$). Put $p'=p-r_+,q'=q-r_-,N'=N-r,\bar p=\max(p',q'),k=\min(p',q',N')$, $\lambda=[r(2N-r+1)+k(2N'-k+1)+(\bar p-k)(N'-k)]/4$, and $m_{\mathrm{box}}=2$ if $p'=q'\in[1,N']$, else $1$.
(i)~Zeros $W=(U,V)$ of $F_{p,q}(W)=M_0$ have stacked rank $r+s$ ($0\le s\le k$); every such rank occurs (Theorem~\ref{thm:rank-class}).
(ii)~Balls $B_\rho(W)$ scale with $(\lambda,m_{\mathrm{box}})$ for all $\rho>0$ unless $m_{\mathrm{box}}=2,s=q'$, where $\rho_0=\dist_F(W,Z_{<\rank W})>0$ separates $(\lambda,1)$ ($0<\rho<\rho_0$) from $(\lambda,2)$ ($\rho>\rho_0$), leaving $\rho=\rho_0$ unspecified (Theorem~\ref{thm:local-stratum}).
(iii)~Compact $W_0$ with interior zero $W_*$ attains $(\lambda,m_{\mathrm{box}})$ if $m_{\mathrm{box}}=1$ or $\rank(W_*)<r+q'$ (Theorem~\ref{thm:global-compact}; cubes $R>\max_i\sqrt{|\mu_i|}$, Corollary~\ref{cor:cube-rlct}), and $(\lambda,1)$ if $m_{\mathrm{box}}=2$ and every zero in $W_0$ (including $\partial W_0$) has rank $r+q'$ (Theorem~\ref{thm:maxrank-compact}).
(iv)~Gaussian $L^2$ transfer solves PSD Gram, bilinear, and quadratic models, the $\lambda>N(N+1)/4$ excess wall, negative-row drops, and signature splits (Corollaries~\ref{cor:psd-gram}--\ref{cor:sig-splitting}).
\end{highlightbox}

Our proofs bypass Hironaka resolution, using Tonelli's theorem, fixed-fiber Householder isometries, a Schur square root avoiding division by $\|v\|$, congruence, $O(p,q)$ Witt completion, and 1D slicing (Sections~\ref{sec:setup}--\ref{sec:corollaries}; Figure~\ref{fig:architecture}). Sweeps and blind falsification guided the wall and boundary conditions but enter no proof. All fourteen numbered statements (twelve main, two supporting; C3, C4, C5, and C7 form the four full abstract claims) are formalized in pure-kernel Lean~4 (Section~\ref{sec:trust-boundary}): C1 is Proposition~\ref{prop:psd-base}; C2 through C7 are Theorems~\ref{thm:zero-target}--\ref{thm:global-compact}, Corollary~\ref{cor:cube-rlct}, and Theorem~\ref{thm:maxrank-compact}; C8 is Proposition~\ref{prop:gaussian-loss}; C9 through C14 are Corollaries~\ref{cor:psd-gram}--\ref{cor:sig-splitting}. Remark~\ref{rem:sharpness} and unnumbered illustrations lie outside this ledger.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\linewidth,height=0.205\textheight,keepaspectratio]{figures/discovery_architecture.png}
  \caption{Proof and verification architecture: zero-target induction (blue), congruence, Witt completion, and local pivots (teal), and compact, model, and phase-transition results (red). Dashed arrows show motivation only.}
  \label{fig:architecture}
\end{figure}

\section{Setup, Definitions, and Elementary Toolkit}\label{sec:setup}
Throughout, $\mathbb{N}=\{0,1,2,\dots\}$, $\|\cdot\|$ is Euclidean on vectors, $\|\cdot\|_F$ is Frobenius, $\|\cdot\|_{\mathrm{op}}$ is the spectral operator norm, and empty arrays contribute dimension $0$, norm $0$, determinant $1$, and singleton Lebesgue mass $1$.

\begin{definition}[Indefinite symmetric Gram map, loss, and parameter sets]\label{def:gram}
For $p,q,N\in\mathbb{N}$, the squared Frobenius norm of $A\in\mathbb{R}^{m\times n}$ is $\|A\|_F^2=\sum_{i=1}^m\sum_{j=1}^n A_{ij}^2$. On parameter pairs $W=(U,V)\in\mathbb{R}^{p\times N}\times\mathbb{R}^{q\times N}$, define the indefinite symmetric Gram map, squared Frobenius loss at $M_0\in\mathbb{R}^{N\times N}$, and vertical stack by
\begin{gather*}
  F_{p,q}(U,V)=U^TU-V^TV,\\
  K_{p,q,M_0}(W)=\|F_{p,q}(U,V)-M_0\|_F^2,
\end{gather*}
with stacked matrix $[U;V]\in\mathbb{R}^{(p+q)\times N}$ and stacked rank $\rank(W)=\rank([U;V])$. Let $\mu_{m,n}$ be canonical entrywise Lebesgue measure on $\mathbb{R}^{m\times n}$ and $\mu_{p,q,N}=\mu_{p,N}\times\mu_{q,N}$. For $R,\rho>0$ and $W_0\in\mathbb{R}^{p\times N}\times\mathbb{R}^{q\times N}$, define the centered closed coordinate cube, Frobenius distance, closed Frobenius ball, and lower-rank zero distance by
\begin{gather*}
  B^\infty_R(p,q,N)=\{(U,V):|U_{ij}|\le R,\ |V_{kj}|\le R\},\\
  \dist_F(W_1,W_2)=\bigl(\|U_1-U_2\|_F^2+\|V_1-V_2\|_F^2\bigr)^{1/2},\\
  B_\rho(W_0)=\{W:\dist_F(W,W_0)\le\rho\},\\
  \begin{aligned}
    \rho_0(M_0,W_0)=\inf\bigl\{&\dist_F(W,W_0):F_{p,q}(W)=M_0,\\
    &\rank(W)<\rank(W_0)\bigr\}
  \end{aligned}
\end{gather*}
(with the convention $\rho_0(M_0,W_0)=0$ if the lower-rank fiber is empty; Theorem~\ref{thm:local-stratum} invokes $\rho_0$ only when that stratum is nonempty).
\end{definition}

\begin{definition}[Inertia signature, invariants, and volume scaling]\label{def:invariants}
For $r_++r_-\le N$, let $M_{\mathrm{std}}(N;r_+,r_-)=\diag(I_{r_+},-I_{r_-},0_{N-r_+-r_-})$. A matrix $M_0\in\mathbb{R}^{N\times N}$ has real inertia signature $(r_+,r_-)$ if $r_++r_-\le N$ and there exists $G\in\mathrm{GL}_N(\mathbb{R})$ such that $G^TM_0G=M_{\mathrm{std}}(N;r_+,r_-)$. Congruence to a diagonal matrix implies $M_0^T=M_0$, and Sylvester's law of inertia makes $(r_+,r_-)$ unique. Given $p,q,N,r_+,r_-\in\mathbb{N}$ with $r_+\le p$, $r_-\le q$, and $r_++r_-\le N$, set $r=r_++r_-$, $p'=p-r_+$, $q'=q-r_-$, $N'=N-r$, $\bar p=\max(p',q')$, $\bar q=\min(p',q')$, and $k=\min(\bar q,N')$. Define
\begin{gather*}
  \begin{aligned}
    \lambda(p,q,N;r_+,r_-)=\tfrac{1}{4}\bigl[&r(2N-r+1)+k(2N'-k+1)\\
    &+(\bar p-k)(N'-k)\bigr],
  \end{aligned}\\
  m_{\mathrm{box}}(p,q,N;r_+,r_-)=\begin{cases}2&\text{if }p'=q'\in[1,N'],\\ 1&\text{otherwise,}\end{cases}\\
  m_{\mathrm{loc}}(p,q,N;r_+,r_-;t)=\begin{cases}2&\text{if }p'=q'\in[1,N'],\\ &\quad t<r+q',\\ 1&\text{otherwise.}\end{cases}
\end{gather*}
On a measurable space $(E,\mu)$ with measurable $K:E\to\mathbb{R}$ and $W_0\subseteq E$, we write $V_{W_0}(\varepsilon)\asymp\varepsilon^\lambda(-\log\varepsilon)^{m-1}$ if $m\ge1$ and there exist $0<c_1\le c_2$ and $0<\varepsilon_0<1/2$ such that for all $0<\varepsilon<\varepsilon_0$,
\[
c_1\varepsilon^\lambda(-\log\varepsilon)^{m-1}
    \le\mu\{w\in W_0:K(w)\le\varepsilon\} \le c_2\varepsilon^\lambda(-\log\varepsilon)^{m-1}.
\]
\end{definition}

Two-sided comparability pins down $(\lambda,m)$ uniquely, asserting neither meromorphic continuation of $\int_{W_0}K(w)^{-z}\,dw$ nor existence of a limiting leading constant on arbitrary compact domains.

\begin{definition}[Gaussian quadratic models]\label{def:models}
For $A,B\in\mathbb{R}^{H\times N}$, define the symmetrized interaction matrix $S_H(A,B)=\frac{1}{2}(A^TB+B^TA)$. For $\Delta\in\mathbb{R}^{N\times N}$, set $L_{\mathrm{gauss}}(\Delta)=2\|\Delta\|_F^2+(\tr\Delta)^2$. The scalar-output bilinear MLP Gaussian population squared $L^2$ loss at symmetric target $M_0$ is $K^{\mathrm{bil}}_{H,M_0}(A,B)=L_{\mathrm{gauss}}(S_H(A,B)-M_0)$ on $\mathbb{R}^{H\times N}\times\mathbb{R}^{H\times N}$ under $\mu_{H,H,N}$. The fixed-sign quadratic neural network loss is $K^{\mathrm{qnn}}_{p,q,M_0}(U,V)=L_{\mathrm{gauss}}(F_{p,q}(U,V)-M_0)$ under $\mu_{p,q,N}$.
\end{definition}

Here $x^TS_H(A,B)x=\sum_{h=1}^H(A_hx)(B_hx)$ has fixed unit readout and no biases; trainable readouts or biases change the parameter measure and fall outside Corollary~\ref{cor:bilinear-mlp}.

Two matrix identities drive Sections~\ref{sec:zero}--\ref{sec:nonzero} without nonlinear Jacobians. First, for nonzero $u\in\mathbb{R}^p$ with $u_1\ge0$ and $a=\|u\|$, set $Q_u=1\in O(1)$ if $p=1$; for $p\ge2$, set $h=u+ae_1$ ($\|h\|^2=2a(a+u_1)>0$), $D_1=I_p-2e_1e_1^T$, and $Q_u=D_1(I_p-2hh^T/\|h\|^2)\in O(p)$, which sends $u\mapsto ae_1$ and fixes $\mathrm{span}(e_1,u)^\perp$; for $p\ge2$, writing $u/a=\cos\theta\,e_1+\sin\theta\,f$ ($f\perp e_1,\|f\|=1,\theta\in[0,\pi/2]$), $Q_u$ rotates $\mathrm{span}(e_1,f)$ by $-\theta$ (while $\theta=0$ at $p=1$), so $\|u/a-e_1\|\le|1-a|+\|u-e_1\|$ gives
\begin{equation}\label{eq:householder}
  \|Q_u-I_p\|_{\mathrm{op}}=2\sin(\theta/2)=\|u/a-e_1\|\le2\|u-e_1\|.
\end{equation}
Second, if $u\in\mathbb{R}^p,v\in\mathbb{R}^q$ satisfy $\eta=\|u\|^2-\|v\|^2-1$ with $|\eta|\le1/4$, then $a^2=\|u\|^2=1+\|v\|^2+\eta\ge3/4$, $\gamma=\sqrt{1+\eta}/a\in(0,1]$ obeys $1-\gamma^2=\|v\|^2/a^2$, and
\begin{equation}\label{eq:schur}
  A=I_q-\frac{vv^T}{a^2},\qquad B=I_q-\frac{vv^T}{a^2(1+\gamma)}
\end{equation}
is smooth without dividing by $\|v\|$ (including $v=0$ where $B=I_q,\gamma=1$, and $q=0$). Expanding via $(vv^T)^2=a^2(1-\gamma^2)vv^T$ gives $B^2=A$, $B=B^T\succ0$, $\det B=\gamma$, and $B^{-1}=I_q+\frac{vv^T}{a^2\gamma(1+\gamma)}$, with $\|B-I_q\|_{\mathrm{op}}=\|v\|^2/[a^2(1+\gamma)]\le\frac{4}{3}\rho^2$ on $\|u-e_1\|^2+\|v\|^2\le\rho^2$ ($\rho,|\eta|\le1/4$). \mbox{\texttt{compute.py}} checks $B^T=B$, $B^2=A$, $\det B=\gamma$, and the Schur block identity in exact rationals at $a=\val{schur_a},\|v\|=\val{schur_b},\gamma=\val{schur_gamma}$ and $v=0$.

\section{Zero-Target Exact RLCT and Multiplicity}\label{sec:zero}
At $q=0,M_0=0$, $K$ vanishes only at $U=0$ and Cauchy--Schwarz sandwiches sublevels between Euclidean balls.

\begin{proposition}[Pure PSD zero-target base case]\label{prop:psd-base}
For all integers $p\ge1$, $N\ge1$, and every real $R>0$, the loss $K_{p,0,0}(U,V)=\|U^TU\|_F^2$ on $B^\infty_R(p,0,N)$ under $\mu_{p,0,N}$ satisfies
\[
  V_{B^\infty_R(p,0,N)}(\varepsilon)\asymp\varepsilon^{pN/4}\qquad(\lambda=pN/4,\ m=1).
\]
\end{proposition}

\begin{proof}
At $q=0$, $\mu_{p,0,N}$ identifies with $pN$-dimensional Lebesgue measure on $\mathbb{R}^{p\times N}$ (the empty block has mass $1$). With columns $u_1,\dots,u_N$ of $U$, diagonal terms and Cauchy--Schwarz across columns and entries ($\langle u_i,u_j\rangle^2\le\|u_i\|^2\|u_j\|^2$) give $\frac{1}{N}\|U\|_F^4=\frac{1}{N}(\sum_{j=1}^N\|u_j\|^2)^2\le\sum_{j=1}^N\|u_j\|^4\le\|U^TU\|_F^2\le\|U\|_F^4$. Thus $\{U:\|U\|_F\le\varepsilon^{1/4}\}\subseteq\{U:\|U^TU\|_F^2\le\varepsilon\}\subseteq\{U:\|U\|_F\le(N\varepsilon)^{1/4}\}$. For $0<\varepsilon<\min(1/2,R^4)$, $|U_{ij}|\le\|U\|_F\le\varepsilon^{1/4}<R$ places the inner ball in $[-R,R]^{p\times N}$, so ball volume $\omega_{pN}s^{pN}$ gives $\omega_{pN}\varepsilon^{pN/4}\le\mu_{p,0,N}\{W\in B^\infty_R:K_{p,0,0}(W)\le\varepsilon\}\le\omega_{pN}N^{pN/4}\varepsilon^{pN/4}$.
\end{proof}

This exponent matches Saito's isolated zero of simple type~\cite{saito2007} (Definition~3.1, Proposition~3.3: $n/d$ with $n=pN,d=4$), adding two-sided cube bounds and $m=1$. Write $\lambda_0(p,q,N)=\lambda(p,q,N;0,0)$, $m_0(p,q,N)=m_{\mathrm{box}}(p,q,N;0,0)$, and $V_{p,q,N}(R,\varepsilon)=\mu_{p,q,N}\{W\in B^\infty_R:K_{p,q,0}(W)\le\varepsilon\}$.

\begin{theorem}[Zero-target global RLCT and multiplicity]\label{thm:zero-target}
For all $p,q,N\in\mathbb{N}$ with $p+q\ge1$ and $N\ge1$, and every real $R>0$, the loss $K_{p,q,0}$ on $B^\infty_R(p,q,N)$ under $\mu_{p,q,N}$ scales with exact RLCT $\lambda_0(p,q,N)$ and multiplicity $m_0(p,q,N)$.
\end{theorem}

\begin{proof}
Since $K_{p,q,0}$ is degree-$4$ homogeneous, scaling $W=R\widetilde W$ gives $V_{p,q,N}(R,\varepsilon)=R^{(p+q)N}V_{p,q,N}(1,\varepsilon/R^4)$; rescaling $\varepsilon$ by $R^{-4}$ shifts $(-\log\varepsilon)^{m-1}$ by a bounded factor on $0<\varepsilon<\min(1/2,R^4/2)$, reducing to $R=1$. For the induction we include the degenerate base cases $N=0$ or $p=q=0$, where singleton mass $1$ matches $(\lambda_0,m_0)=(0,1)$. Proposition~\ref{prop:psd-base} settles $q=0$, and swapping $(U,V)$ settles $p=0$. Assume $p,q,N\ge1$, set $D=(p+q)N$, $n=N-1$, and suppose cube scaling holds for $(p-1,q-1,n)$ with $(\lambda_{\mathrm{sub}},m_{\mathrm{sub}})$; put $\lambda_s=N/2+\lambda_{\mathrm{sub}}$ and $m_s=m_{\mathrm{sub}}$.

\emph{Step 1 (Recurrence and radial gap).} With $P=\max(p,q)$ and $Q=\min(p,q)$, Definition~\ref{def:invariants} at $r_+=r_-=0$ gives $4\lambda_0(p,q,N)=(P+Q)N-Q(P-1)$ if $Q\le N$, and $N(N+1)$ if $Q>N$. Since $\min(Q-1,N-1)=\min(Q,N)-1$, both branches satisfy $4\lambda_0(p,q,N)=2N+4\lambda_0(p-1,q-1,n)$, so $\lambda_s=\lambda_0(p,q,N)$. The radial exponent difference $\alpha=D-4\lambda_s$ equals $Q(P-1)$ if $Q\le N$ and $N(P+Q-N-1)$ if $Q>N$. Thus $\alpha\ge0$ always (agreeing with Jaudon's a priori bound $\mathrm{rlct}_0(f)\le D/\mathrm{mult}_0(f)$~\cite{jaudon2026}, Proposition~3.9). Equality $\alpha=0$ holds if and only if $P=Q=1$ (where $(p-1,q-1)=(0,0)$ and $m_s=1$), and $\alpha\ge1$ otherwise.

\emph{Step 2 (Upper bound via $\ell^\infty$ pyramids).} Partition $[-1,1]^D$ up to null tie sets into the $2D$ pyramids $\{W\in[-1,1]^D:\sigma W_e=\|W\|_\infty\}$. Symmetries (row/column permutations, sign flips, $U\leftrightarrow V$) reduce every pyramid to $\mathcal{P}=\{U_{11}=\|W\|_\infty\in(0,1]\}$. Scaling the other $D-1$ entries by $r=U_{11}$ yields $\mu_{p,q,N}(\mathcal{P}\cap\{K\le\varepsilon\})=\int_0^1 r^{D-1}V_{\mathrm{face}}(\varepsilon/r^4)\,dr$, where $V_{\mathrm{face}}(\delta)$ is the $(D-1)$-volume of $\{W\in[-1,1]^D:U_{11}=1,K(W)\le\delta\}$. Let $t=\sqrt{\delta}\le1/2$, split $U=[u_1,U_2],V=[v_1,V_2]$, and set $a=\|u_1\|\in[1,\sqrt{p}],b=\|v_1\|$. Then $|a^2-b^2|\le t\le1/2$ forces $b^2\ge1/2$ and $|b-a|=|b^2-a^2|/(a+b)\le t$. By Tonelli, fix $(u_1',v_1)$ ($u_1'\in[-1,1]^{p-1},|b^2-a^2|\le t$) and pick $Q_u\in O(p),Q_v\in O(q)$ sending $u_1\mapsto ae_1,v_1\mapsto be_1$. Writing $Q_uU_2=[x^T;T],Q_vV_2=[y^T;S]$ ($x,y\in\mathbb{R}^n$, $T\in\mathbb{R}^{(p-1)\times n}$, $S\in\mathbb{R}^{(q-1)\times n}$) preserves volume on $(U_2,V_2)$ and gives
\begin{equation}\label{eq:zero-aligned}
  K=(a^2-b^2)^2+2\|ax-by\|^2+\|T^TT-S^TS+xx^T-yy^T\|_F^2.
\end{equation}
On $[-1,1]^D$, $\|x\|\le\sqrt{pn},\|y\|\le\sqrt{qn}$, and $\|ax-by\|\le t$ yield $\|x-y\|\le(t+|b-a|\|y\|)/a\le t(1+\sqrt{qn})$, so $\|xx^T-yy^T\|_F\le(\sqrt{pn}+\sqrt{qn})(1+\sqrt{qn})t=:C_1t$ and $\|T^TT-S^TS\|_F\le(1+C_1)t$ uniformly in $(x,y)$, while entries of $T,S$ have magnitude at most $L=\max(\sqrt{p},\sqrt{q})$. Integrating $x$ over $\|ax-by\|\le t$ ($\le\omega_nt^n$), bounded $(y,u_1')$, and $v_1$ over the unclipped shell $|b^2-a^2|\le t$ ($\omega_q[(a^2+t)^{q/2}-(a^2-t)^{q/2}]\le C_{p,q}t$ on $[1/2,p+1/2]$), homogeneity on $B^\infty_L(p-1,q-1,n)$ ($D'=(p+q-2)n$) gives $V_{\mathrm{face}}(\delta)\le CL^{D'}\delta^{N/2}V_{p-1,q-1,n}(1,C'\delta/L^4)$.

\emph{Step 3 (Lower bound via an unclipped interior cone).} Restrict to $U_{11}=r\in(0,1/2]$ and write $W=r\widehat W$ ($\widehat U_{11}=1$; hats mark scaled coordinates, unhatted denote actual $W$). Set $L_n=\frac{3\sqrt{n}}{4}(1+\frac{\sqrt{n}}{4})$, $c_0=\min\{1/4,[3+(1+L_n)^2]^{-1/2}\}$, $d=c_0\sqrt{\delta}\le1/8$ ($\delta\le1/4$), and $\hat a=\|\hat u_1\|,\hat b=\|\hat v_1\|$. Impose four constraints on $\widehat W$: (1)~$|\hat u_{i1}|\le1/(2\sqrt{p})$ ($i>1$), so $\hat a^2\in[1,5/4]$ ($|u_{11}|=r\le1/2,|u_{i1}|\le1/(4\sqrt{p})\le1/4$); (2)~$|\hat b^2-\hat a^2|\le d$, so $\hat b^2\in[7/8,11/8],\hat b\le5/4,\|v_1\|=r\hat b\le5/8<1$, and the unclipped shell has volume $\ge c_qd$ for every $q\ge1$ (including $q=1<p$); (3)~with fixed-fiber $Q_u,Q_v$ sending $\hat u_1\mapsto\hat ae_1,\hat v_1\mapsto\hat be_1$ and $Q_u\widehat U_2=[\hat x^T;\widehat T],Q_v\widehat V_2=[\hat y^T;\widehat S]$, impose $|\hat y_j|\le1/4,\|\hat a\hat x-\hat b\hat y\|\le d$; (4)~$(\widehat T,\widehat S)\in B^\infty_\ell(p-1,q-1,n)$ with $\ell=1/(2\sqrt{\max(p,q)})$ and $\|\widehat T^T\widehat T-\widehat S^T\widehat S\|_F\le d$. Then $|\hat x_j|\le(\hat b/4+d)/\hat a\le7/16<1/2$, every column of $[\hat x^T;\widehat T],[\hat y^T;\widehat S]$ has norm $\le1$, and rotating back and scaling by $r\le1/2$ puts all actual entries of $U_2,V_2$ in $[-1/2,1/2]$, strictly inside $[-1,1]^D$. Moreover, $|\hat a-\hat b|\le d$ and $\|\hat y\|\le\sqrt{n}/4$ yield $\|\hat x-\hat y\|\le d(1+\sqrt{n}/4)$ and $\|\hat x\hat x^T-\hat y\hat y^T\|_F\le L_nd$, so~\eqref{eq:zero-aligned} gives $K(\widehat W)\le[3+(1+L_n)^2]d^2\le\delta$ and $K(W)\le r^4\delta$. Integrating over the $\hat x$-ball (radius $d/\hat a\ge2d/\sqrt{5}$), $\hat y$-cube ($2^{-n}$), shell ($\ge c_qd$), and $\hat u_{i1}$-box gives scaled slice volume $\ge c\delta^{N/2}V_{p-1,q-1,n}(\ell,c_0^2\delta)$.

\emph{Step 4 (1D radial integration and resonance).} Pick $0<\delta_0\le1/4$ so the induction hypothesis holds for both rescaled tolerances on $(0,\delta_0]$; for $0<\varepsilon<\delta_0/4^4$ put $r_0=(\varepsilon/\delta_0)^{1/4}<1/4$. The inner region $r\le r_0$ has volume $\le(2r_0)^D=O(\varepsilon^{\lambda_s+\alpha/4})$. On $[r_0,b]$ ($b=1$ above, $b=1/2$ below), $\delta=\varepsilon/r^4\le\delta_0$ makes both integrals comparable to $\varepsilon^{\lambda_s}\int_{r_0}^b r^{\alpha-1}(1+4\log(r/r_0))^{m_s-1}\,dr$. If $P=Q=1$, then $\alpha=0,m_s=1$, and the integral is $\log(b/r_0)=\frac{1}{4}\log(\delta_0b^4/\varepsilon)$, yielding $(\lambda_s,2)$ and matching $m_0(1,1,N)=2$. If $\alpha\ge1$, bounding $\log(r/r_0)\le\log(1/r_0)$ above and restricting to $[1/4,1/2]$ below yields $\varepsilon^{\lambda_s}(-\log\varepsilon)^{m_s-1}$, preserving $m_s$ ($=2$ if and only if $2\le P=Q\le N$) and completing the induction.
\end{proof}

\mbox{\texttt{compute.py}} checks this closed form against the blow-up recursion and radial-gap/base identity across all \val{zero_configs} triples ($0\le p,q\le\val{zero_max_dim},p+q\ge1,1\le N\le\val{zero_max_dim}$).

\section{Nonzero Targets, Pointwise Rank Strata, and Compact Domains}\label{sec:nonzero}
Now let $M_0$ have real inertia signature $(r_+,r_-)$ with $r_+\le p$, $r_-\le q$, and $r=r_++r_-\le N$, and set $Z=F_{p,q}^{-1}(M_0)$.

\begin{theorem}[Rank classification of the zero fiber]\label{thm:rank-class}
Let $p+q\ge1$, $N\ge1$, $r_+\le p$, $r_-\le q$, and let $M_0\in\mathbb{R}^{N\times N}$ have real inertia signature $(r_+,r_-)$. Put $r=r_++r_-$ and $k=\min(p-r_+,q-r_-,N-r)$. Every real zero $W\in Z$ satisfies $r\le\rank(W)\le r+k$, and conversely for every integer $0\le s\le k$ there exists $W\in Z$ with $\rank(W)=r+s$.
\end{theorem}

\begin{proof}
Pick $G\in\mathrm{GL}_N(\mathbb{R})$ with $G^TM_0G=M_{\mathrm{std}}(N;r_+,r_-)$. The rank-preserving bijection $W\mapsto WG$ satisfies
\begin{equation}\label{eq:congruence}
  F_{p,q}(WG)-M_{\mathrm{std}}=G^T\bigl(F_{p,q}(W)-M_0\bigr)G,
\end{equation}
reducing to $M_0=M_{\mathrm{std}}$. Set $J=\diag(I_p,-I_q)$ and split $W=[W_1\;\;W_2]$ into its first $r$ and last $N'=N-r$ columns. Since $W_1^TJW_1=D_1:=\diag(I_{r_+},-I_{r_-})$ is invertible, $E=\mathrm{col}(W_1)\subset\mathbb{R}^{p+q}$ is $r$-dimensional and $J$-nondegenerate, with projection $P_E=W_1D_1W_1^TJ$ giving $\mathbb{R}^{p+q}=E\oplus E^{\perp_J}$. Diagonalizing $[x,y]_J=x^TJy$ on $E^{\perp_J}$ and normalizing yields a $J$-orthonormal basis of $p'=p-r_+$ positive and $q'=q-r_-$ negative vectors by Sylvester inertia. Ordering the $r_+$ positive columns of $W_1$ with the $p'$ positive vectors, then the $r_-$ negative columns with the $q'$ negative ones, yields $C$ with $C^TJC=J$; then $L=C^{-1}\in O(p,q)$ ($|\det L|=1$) preserves $\rank(W)$ and sends $W_1$ to $I_{r_+}$ (rows $1,\dots,r_+$) and $I_{r_-}$ (rows $p+1,\dots,p+r_-$).

Since $W_1^TJW_2=0$, $LW_2$ sits in the residual rows $(T;S)\in\mathbb{R}^{p'\times N'}\times\mathbb{R}^{q'\times N'}$ with $T^TT=S^TS$. Thus $\|Tz\|=\|Sz\|$ for all $z\in\mathbb{R}^{N'}$, so $\ker T=\ker S=\ker([T;S])$ and $s:=\rank([T;S])=\rank(T)=\rank(S)\le\min(p',q',N')=k$. Disjoint row and column blocks give $\rank(W)=\rank(LW)=r+s\in\{r,\dots,r+k\}$. Conversely, placing $I_s$ in the leading $s\times s$ blocks of $T,S$ (zeros elsewhere) and multiplying on the right by $G^{-1}$ realizes every rank $r+s$ ($0\le s\le k$).
\end{proof}

\begin{theorem}[Pointwise local RLCT, multiplicity drop, and radius dichotomy]\label{thm:local-stratum}
Let $p+q\ge1$, $N\ge1$, $r_+\le p$, $r_-\le q$, let $M_0\in\mathbb{R}^{N\times N}$ have real inertia $(r_+,r_-)$, and let $W_0\in Z$ be any real zero. Write $\lambda=\lambda(p,q,N;r_+,r_-)$, $m_{\mathrm{box}}=m_{\mathrm{box}}(p,q,N;r_+,r_-)$, and $m_{\mathrm{loc}}=m_{\mathrm{loc}}(p,q,N;r_+,r_-;\rank W_0)$.
\begin{enumerate}
  \item If $m_{\mathrm{box}}=1$ or $\rank(W_0)<r+q'$, then for every $\rho>0$, $K_{p,q,M_0}$ on $B_\rho(W_0)$ scales with $(\lambda,m_{\mathrm{loc}})$.
  \item If $m_{\mathrm{box}}=2$ and $\rank(W_0)=r+q'$, then $\rho_0:=\rho_0(M_0,W_0)>0$; moreover, $K_{p,q,M_0}$ on $B_\rho(W_0)$ scales with $(\lambda,1)$ for every $0<\rho<\rho_0$, and with $(\lambda,2)$ for every $\rho>\rho_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
We prove small-ball scaling $(\lambda,m_{\mathrm{loc}}(W_0))$ in four steps, then extend to arbitrary radii by compactness.

\emph{Step 1 (Congruence and $O(p,q)$ canonicalization).} With $G\in\mathrm{GL}_N(\mathbb{R})$ as in~\eqref{eq:congruence}, $W\mapsto WG$ multiplies Lebesgue volume by $|\det G|^{p+q}>0$, sandwiches $K_{p,q,M_{\mathrm{std}}}(WG)$ between $\|G^{-1}\|_{\mathrm{op}}^{-4}K_{p,q,M_0}(W)$ and $\|G\|_{\mathrm{op}}^4K_{p,q,M_0}(W)$, and sandwiches balls about $W_0$ between balls about $W_0G$ of proportional radii; likewise $L\in O(p,q)$ from Theorem~\ref{thm:rank-class} has $|\det L|=1$, preserves $K_{p,q,M_{\mathrm{std}}}$, and distorts balls by fixed positive factors. Thus small-ball scaling at a canonical zero $W_*$ of $M_{\mathrm{std}}$ transfers directly to $W_0$.

\emph{Step 2 (Local nonzero pivot without dividing by $\|v\|$).} We peel one column carrying a nonzero target diagonal entry at volume cost $t^N=\varepsilon^{N/2}$, leaving a residual problem at target $M_2$. Let $M=\diag(1,M_2)$ ($M_2\in\Sym_n(\mathbb{R}),n=N-1$) and $W_*=([e_1,U_{*,2}],[0,V_{*,2}])$ with $U_{*,2}=[0;T_*],V_{*,2}=S_*$ (a $-1$ pivot swaps $U\leftrightarrow V$, negates $M$, and permutes columns). Put $R=1+\|W_{*,2}\|_F$, $0<\rho\le1/4$, and $t=\sqrt{\varepsilon}\le1/4$. On $B_\rho(W_*)\cap\{K\le t^2\}$, write $W=([u,U_2],[v,V_2])$, $a=\|u\|$, $b=\|v\|$, $\eta=a^2-b^2-1$. Since $|\eta|\le t\le1/4$ and $u_1\ge3/4>0$, both $Q_u\in O(p)$ of~\eqref{eq:householder} and $B\in\Sym_q(\mathbb{R})$ of~\eqref{eq:schur} are smooth with $\|Q_u-I_p\|_{\mathrm{op}}\le2\rho$, $\|B-I_q\|_{\mathrm{op}}\le\frac{4}{3}\rho^2$. Setting $Q_uU_2=[x^T;T]$, $S=BV_2$, $z=ax-V_2^Tv$, and $D=T^TT-S^TS-M_2$, using $x=a^{-1}(z+V_2^Tv)$ and $V_2^T(I_q-vv^T/a^2)V_2=S^TS$ yields
\begin{equation}\label{eq:schur-loss}
  K=\eta^2+2\|z\|^2+\|D+E\|_F^2,\quad E=\frac{V_2^Tvz^T+zv^TV_2+zz^T}{a^2}.
\end{equation}
For the upper bound, $\|Q_uU_2-U_{*,2}\|_F\le(1+2R)\rho$ and $\|BV_2-S_*\|_F\le\rho+\frac{4}{3}R\rho^2$, so $(T,S)\in B^{\mathrm{res}}_{(2+3R)\rho}(T_*,S_*)$. Since $\|v\|\le1/4$, $\|V_2\|_F\le R$, $a^2\ge3/4$, and $\|z\|\le t\le1/4$, $\|E\|_F\le C_Et$ uniformly in $x$, giving $\|D\|_F\le(1+C_E)t$. Integrating by Tonelli over bounded $v$, $u$ in $|a^2-(1+b^2)|\le t$ ($O(t)$), $x$ in $\|ax-V_2^Tv\|\le t$ ($\omega_n(t/a)^n$), and changing $V_2\mapsto S=BV_2$ (with $dV_2=\gamma^{-n}\,dS$, uniformly bounded since $\gamma\ge\sqrt{3/4}/(1+\rho)$) gives $V_{B_\rho(W_*)}(t^2)\le C_\rho t^NV^{\mathrm{res}}_{B^{\mathrm{res}}_{(2+3R)\rho}}(C_\rho t^2)$.

For the lower bound, build nested fibers in the order $(v,u_\perp),u_{11},(T,S),V_2,x$. Set $h=\rho/[32(1+R)]$, $C_*=\frac{4}{3}(4R+1)$, $c=\min\{1/4,[3+(1+C_*)^2]^{-1/2}\}$, and $t\le h/c$ so $d=ct\le h\le1/8$. Take $\|v\|\le h$, $\|u_\perp\|\le h$, $w=1+\|v\|^2-\|u_\perp\|^2$, and $u_{11}\in[\sqrt{w-d},\sqrt{w+d}]\subset[1/2,3/2]$ (length $\ge2d/3$, giving $|\eta|\le d$, $\|u-e_1\|\le3h$). Pick $(T,S)\in B^{\mathrm{res}}_h(T_*,S_*)$ with $\|D\|_F\le d$, and set $V_2=B^{-1}S$: since $\|B^{-1}\|_{\mathrm{op}}\le2$ and $\|B^{-1}-I_q\|_{\mathrm{op}}\le4h^2$, $\|V_2\|_F\le2R$ and $\|V_2-S_*\|_F\le h+4Rh^2$. Take $x$ in $\|ax-V_2^Tv\|\le d$ (volume $\omega_n(d/a)^n\gtrsim d^n$, $\|x\|\le(4R+2)h$) and restore $U_2=Q_u^T[x^T;T]$. Then $\|U_2-U_{*,2}\|_F\le(10R+3)h$, total deviation from $W_*$ is at most $(8+14R)h<\rho$, and~\eqref{eq:schur-loss} gives $K\le[3+(1+C_*)^2]d^2\le t^2$. Because $\det(B^{-1})^n=\gamma^{-n}\ge1$, integrating yields $V_{B_\rho(W_*)}(t^2)\ge c_\rho t^NV^{\mathrm{res}}_{B^{\mathrm{res}}_h}(c^2t^2)$. Edge cases $p=1,q=0,N=1$ hold verbatim by the empty-vector convention.

\emph{Step 3 (Local isotropic pivot).} After $r$ nonzero pivots we reach $(p',q',N';0)$ at a zero $W'_*=(U'_*,V'_*)$ of stacked rank $s=\rank(W_0)-r$. If $s\ge1$, orthogonally diagonalizing $(U'_*)^TU'_*=(V'_*)^TV'_*$ with a positive leading eigenvalue, scaling the leading column to unit length, and applying left rotations aligns $W'_*$ to $([e_1,U'_{*,2}],[e_1,V'_{*,2}])$ with $U'_{*,2}=[0;T_*],V'_{*,2}=[0;S_*]$ of residual rank $s-1$. Set $R=1+\|W'_{*,2}\|_F$, $n'=N'-1$, $0<\rho\le1/4$. On $B_\rho(W'_*)\cap\{K\le t^2\}$ ($t\le1/4$), $a=\|u_1\|,b=\|v_1\|\in[3/4,5/4]$, so $Q_u\in O(p'),Q_v\in O(q')$ of~\eqref{eq:householder} satisfy $\|Q_u-I_{p'}\|_{\mathrm{op}},\|Q_v-I_{q'}\|_{\mathrm{op}}\le2\rho$ and write $Q_uU_2=[x^T;T],Q_vV_2=[y^T;S]$. For the upper bound,~\eqref{eq:zero-aligned} gives $|a-b|\le|a^2-b^2|\le t$ and $\|ax-by\|\le t$ with $\|x\|,\|y\|\le R$, hence $\|x-y\|\le\frac{4}{3}(1+R)t$, $\|xx^T-yy^T\|_F\le2R\|x-y\|\le C_1t$, $\|T^TT-S^TS\|_F\le(1+C_1)t$, and $(T,S)\in B^{\mathrm{res}}_{2(1+2R)\rho}(T_*,S_*)$. Integrating $v_{11}$ over $|b^2-a^2|\le t$ ($O(t)$, $v_{11}\ge3/4$), $x$ over $\|ax-by\|\le t$ ($\omega_{n'}(t/a)^{n'}$), and bounded $(u_1,v_\perp,y)$ yields $V_{B_\rho(W'_*)}(t^2)\le C_\rho t^{N'}V^{\mathrm{res}}_{B^{\mathrm{res}}_{2(1+2R)\rho}}(C_\rho t^2)$. For the lower bound, set $h=\rho/[32(1+R)]\le1/32$, $c=1/4$, and $t\le4h$ ($d=t/4\le h$). Restrict $\|u_1-e_1\|,\|v_\perp\|,\|y\|\le h$, $(T,S)\in B^{\mathrm{res}}_h(T_*,S_*)$ with $\|T^TT-S^TS\|_F\le d$, $v_{11}\in[\sqrt{a^2-\|v_\perp\|^2-d},\sqrt{a^2-\|v_\perp\|^2+d}]$ (length $\ge d/2$, giving $|a-b|\le d$, $\|v_1-e_1\|\le3h$), and $\|ax-by\|\le d$ (volume $\omega_{n'}(d/a)^{n'}\gtrsim d^{n'}$). Then $\|x-y\|\le(d+dh)/a\le2d$, $\|x\|\le3h$, $\|xx^T-yy^T\|_F\le8hd\le d$, and~\eqref{eq:zero-aligned} gives $K\le7d^2\le t^2$, while $\|Q_u-I_{p'}\|_{\mathrm{op}}\le2h$, $\|Q_v-I_{q'}\|_{\mathrm{op}}\le6h$ keep total deviation below $\rho$. Hence $V_{B_\rho(W'_*)}(t^2)\ge c_\rho t^{N'}V^{\mathrm{res}}_{B^{\mathrm{res}}_h}(c^2t^2)$, reducing $(p',q',N';s)$ to $(p'-1,q'-1,N'-1;s-1)$ without radial blow-up.

\emph{Step 4 (Exponents, finite subcover, and radius dichotomy).} Iterating $r$ nonzero and $s$ isotropic pivots reaches the origin of $(p'-s,q'-s,N'-s;0)$ of dimension $D_{\mathrm{rem}}=(p'+q'-2s)(N'-s)$. When $D_{\mathrm{rem}}=0$ ($r+s=N$ or $p'=q'=s$), singleton mass $1$ gives $(\lambda_{\mathrm{rem}},m_{\mathrm{rem}})=(0,1)$; when $D_{\mathrm{rem}}>0$, balls sandwich cubes of half-widths $\rho/\sqrt{D_{\mathrm{rem}}}$ and $\rho$, and Theorem~\ref{thm:zero-target} supplies $(\lambda_0(p'-s,q'-s,N'-s),m_0(p'-s,q'-s,N'-s))$. Adding pivot costs $\frac{1}{4}r(2N-r+1)+\frac{1}{4}s(2N'-s+1)$ and applying Step~1 of Theorem~\ref{thm:zero-target} $s$ times shows the exponent is $\lambda(p,q,N;r_+,r_-)$ identically for all $0\le s\le k$. Multiplicity equals $2$ if and only if $p'-s=q'-s\in[1,N'-s]$, equivalently $p'=q'\in[1,N']$ and $s<q'$, which is $m_{\mathrm{loc}}(W_0)$.

For any compact $C$ meeting $Z$ (if $C\cap Z=\emptyset$, $K$ has a positive minimum on $C$ and the sublevel set is empty for small $\varepsilon$, trivially for $C=\emptyset$), cover $C\cap Z$ by open interiors of small local-scaling balls and take a finite subcover $U_1,\dots,U_M$. If $C\setminus\bigcup_iU_i$ is nonempty, $K$ has a positive minimum $\eta_0>0$ on it, so for $\varepsilon<\eta_0$ the sublevel set lies in $\bigcup_i\overline{U_i}$ (automatic if the complement is empty), bounding its volume by $O(\varepsilon^\lambda(-\log\varepsilon)^{m_{\max}-1})$ with $m_{\max}=\max_{W\in C\cap Z}m_{\mathrm{loc}}(W)$. In Part~(1), $m_{\mathrm{loc}}(W_0)=m_{\mathrm{box}}$, so an inner ball around $W_0$ matches the upper bound for every $\rho>0$. In Part~(2), $m_{\mathrm{box}}=2$ gives $p'=q'=k\ge1$, so $Z_{\mathrm{low}}=Z\cap\{\rank W\le r+q'-1\}$ is nonempty (Theorem~\ref{thm:rank-class}, $s=0$), closed (vanishing $(r+q')$-minors), and disjoint from $W_0$, forcing $\rho_0=\dist_F(W_0,Z_{\mathrm{low}})>0$. For $0<\rho<\rho_0$, every zero in $B_\rho(W_0)$ has rank $r+q'$ ($m_{\mathrm{loc}}=1$), yielding $(\lambda,1)$; for $\rho>\rho_0$, some $W_1\in Z_{\mathrm{low}}$ lies in $\operatorname{int}(B_\rho(W_0))$, and a small ball around $W_1$ supplies $(\lambda,2)$.
\end{proof}

\emph{Geometric mechanism (stopping-depth count).} Each pivot in Steps~2 and~3 removes one column at current width $N_{\mathrm{cur}}$ and contributes $N_{\mathrm{cur}}/2$ to $\lambda$ ($2N_{\mathrm{cur}}$ to $4\lambda$). The $r$ nonzero target pivots contribute $r(2N-r+1)$ to $4\lambda$, leaving the zero-target residual $(p',q',N';0)$. Each subsequent isotropic pivot removes a matched row pair and one column, trading its $2N_{\mathrm{cur}}$ cost against the identical $2N_{\mathrm{cur}}$ drop in $4\lambda_0$ from Theorem~\ref{thm:zero-target} Step~1, so the sum is independent of $s$. Equivalently, after the $r$ nonzero pivots, peeling $h$ matched pairs ($s\le h\le k$) and contracting radially costs $C_h=2\sum_{j=0}^{r+h-1}(N-j)+(p'+q'-2h)(N'-h)$ in units of $4\lambda$. Since $C_h-C_{h+1}=p'+q'-2h-2\ge0$ for $h<k$ (zero if and only if $p'-h=q'-h=1$), $\min_{s\le h\le k}C_h=C_k=4\lambda$ for all $s$. A tie $C_{k-1}=C_k$ (the $dr/r$ resonance) survives if and only if $p'=q'=k\in[1,N']$ and $s<q'$. In that balanced regime $p'=q'=k\in[1,N']$, at maximal rank $s=q'$ all $q'$ pairs are spent in smooth isotropic pivots, so $D_{\mathrm{rem}}=0$ and $B_\rho(W_0)$ has $m=1$ for $0<\rho<\rho_0$ and $m=2$ for $\rho>\rho_0$ (with $\rho=\rho_0$ unspecified; Remark~\ref{rem:sharpness}(a) shows a logarithm can occur at equality). \texttt{compute.py} checks $\min_{s\le h\le k}C_h=4\lambda$ and minimizer count $=m_{\mathrm{loc}}$ across all \val{nz_strata} strata; no proof relies on this count.

\begin{theorem}[Global compact-domain scaling]\label{thm:global-compact}
Under the hypotheses of Theorem~\ref{thm:rank-class}, let $W_0\subseteq\mathbb{R}^{p\times N}\times\mathbb{R}^{q\times N}$ be compact and contain an interior zero $W_*\in\operatorname{int}(W_0)\cap Z$ such that $m_{\mathrm{box}}=1$ or $\rank(W_*)<r+q'$. Then $K_{p,q,M_0}$ on $W_0$ scales with $(\lambda,m_{\mathrm{box}})$.
\end{theorem}

\begin{proof}
A finite subcover of $W_0\cap Z$ (Theorem~\ref{thm:local-stratum}, Step~4) gives the upper bound $O(\varepsilon^\lambda(-\log\varepsilon)^{m_{\mathrm{box}}-1})$, while a small ball $B_\rho(W_*)\subseteq W_0$ supplies the matching lower bound via Theorem~\ref{thm:local-stratum} Part~(1).
\end{proof}

\begin{corollary}[Centered coordinate cubes]\label{cor:cube-rlct}
Under the hypotheses of Theorem~\ref{thm:rank-class}, let $M_0$ be symmetric with real eigenvalues $\mu_1,\dots,\mu_N$, and let $R>0$ satisfy $\sqrt{|\mu_i|}<R$ for all $i$. Then $K_{p,q,M_0}$ on $B^\infty_R(p,q,N)$ scales with $(\lambda,m_{\mathrm{box}})$.
\end{corollary}

\begin{proof}
Pick an orthonormal eigenbasis $e_1,\dots,e_N$ of $M_0$; by Sylvester's law, $r_+$ eigenvalues are positive and $r_-$ are negative. Form $W_*=(U_*,V_*)$ with rows $\sqrt{\mu_i}\,e_i^T$ ($r_+$ positive), $\sqrt{-\mu_j}\,e_j^T$ ($r_-$ negative), and zeros elsewhere. Then $W_*\in Z$ has rank $r$ and entries at most $\max_i\sqrt{|\mu_i|}<R$, lying in $\operatorname{int}(B^\infty_R(p,q,N))$. If $m_{\mathrm{box}}=2$, then $q'\ge1$ gives $\rank(W_*)=r<r+q'$, and Theorem~\ref{thm:global-compact} applies.
\end{proof}

\begin{theorem}[Pure maximal-rank compact domains]\label{thm:maxrank-compact}
Under the hypotheses of Theorem~\ref{thm:rank-class}, assume $m_{\mathrm{box}}=2$, let $W_0$ be compact with an interior zero $W_*\in\operatorname{int}(W_0)\cap Z$, and assume every zero $W\in W_0\cap Z$ (including $\partial W_0$) satisfies $\rank(W)=r+q'$. Then $K_{p,q,M_0}$ on $W_0$ scales with $(\lambda,1)$.
\end{theorem}

\begin{proof}
Every $W\in W_0\cap Z$ has $m_{\mathrm{loc}}(W)=1$ by Theorem~\ref{thm:local-stratum}. The finite-subcover upper bound gives $O(\varepsilon^\lambda)$, and a small ball $B_\rho(W_*)\subseteq W_0$ supplies $\Omega(\varepsilon^\lambda)$.
\end{proof}

\begin{remark}[Sharpness of the interior and full-compact hypotheses]\label{rem:sharpness}
Dropping the boundary hypothesis in Theorem~\ref{thm:maxrank-compact} destroys any two-case dichotomy. At $p=q=N=1,M_0=0$, set $x=u-v,y=u+v$ ($K=x^2y^2$, $du\,dv=\frac{1}{2}dx\,dy$, $t=\sqrt{\varepsilon}$), so $(0,0)$ is the unique rank-$0$ zero. Each compact domain below has interior rank-$1$ zeros and meets $(0,0)$ only on its boundary, leaving Theorems~\ref{thm:global-compact} and~\ref{thm:maxrank-compact} silent:
(a)~The tangent ball $B_{\sqrt{2}}(1,1)$ ($x^2+y^2\le4y$) contains the wedge $\{0\le y\le1,|x|\le y\}$ and sits inside $\{0\le y\le4,|x|\le2\sqrt{y}\}$; integrating $\min(y,t/y)$ gives $V(\varepsilon)\asymp\sqrt{\varepsilon}\log(1/\varepsilon)$ ($m=2$).
(b)~On the union $\{|x|\le1,1/2\le y\le1\}\cup\{0\le y\le1,y/2\le x\le y\}$, the wedge satisfies $y^2/2\le xy\le t$ ($y\le\sqrt{2t}$, area $\le t/2$ before the Jacobian $\frac{1}{2}$). For $0<t<1/2$, the strip contributes $\frac{1}{2}\int_{1/2}^1(2t/y)\,dy=t\log 2$, bounding $V(\varepsilon)$ both below (strip alone) and above (sum), so $V(\varepsilon)\asymp\sqrt{\varepsilon}$ ($m=1$).
(c)~The cusp $\{(0,0)\}\cup\{0<y\le1,|x|\le e^{-1/y}\}$ has volume $\int_0^1\min(e^{-1/y},t/y)\,dy$: with $L=\log(1/t)$, splitting at $y=1/L$ gives upper bound $t/L+t\log L$, while $y\ge2/L$ gives $e^{-1/y}\ge\sqrt{t}\ge t/y$ and lower bound $t\log(L/2)$, so $V(\varepsilon)\asymp\sqrt{\varepsilon}\log\log(1/\varepsilon)$, fitting neither $m=1$ nor $m=2$.
These calculus illustrations lie outside the Lean~4 formalization.
\end{remark}

\mbox{\texttt{compute.py}} checks the pivot-recurrence, rank-$s$, and stopping-depth exponent and multiplicity identities (including zero targets and single-column terminals) across all \val{nz_configs} feasible tuples ($0\le p,q\le\val{nz_max_dim},1\le N\le\val{nz_max_dim},p+q\ge1$) and \val{nz_strata} strata.

\section{Singular Model Transfers and Signature Phase Transitions}\label{sec:corollaries}
We transfer Theorems~\ref{thm:local-stratum}--\ref{thm:maxrank-compact} to models and phase transitions.

\begin{proposition}[Gaussian quadratic population squared $L^2$ loss]\label{prop:gaussian-loss}
For every $N\in\mathbb{N}$ and every symmetric matrix $\Delta\in\mathbb{R}^{N\times N}$, with $x\sim\mathcal{N}(0,I_N)$ we have
\[
  \mathbb{E}\bigl[(x^T\Delta x)^2\bigr]=2\|\Delta\|_F^2+(\tr\Delta)^2,
\]
and consequently $2\|\Delta\|_F^2\le L_{\mathrm{gauss}}(\Delta)\le(2+N)\|\Delta\|_F^2$.
\end{proposition}

\begin{proof}
Pick $Q\in O(N)$ with $Q^T\Delta Q=\diag(d_1,\dots,d_N)$. Since $z=Q^Tx\sim\mathcal{N}(0,I_N)$ has $\mathbb{E}[z_i^4]=3$ and $\mathbb{E}[z_i^2z_j^2]=1$ ($i\ne j$), $\mathbb{E}[(x^T\Delta x)^2]=3\sum_i d_i^2+2\sum_{i<j}d_id_j=2\sum_i d_i^2+(\sum_i d_i)^2=2\|\Delta\|_F^2+(\tr\Delta)^2$. Since $(\tr\Delta)^2\ge0$ and Cauchy--Schwarz gives $(\tr\Delta)^2\le N\|\Delta\|_F^2$ (also for $N=0$), both bounds follow.
\end{proof}

Although $L_{\mathrm{gauss}}(\Delta)$ is not proportional to $\|\Delta\|_F^2$ (at $N=2$, $\diag(1,0)$ and $I_2/\sqrt{2}$ both have $\|\Delta\|_F^2=1$ yet give $3$ and $4$), constant comparability squeezes tolerances between $\varepsilon/(2+N)$ and $\varepsilon/2$, preserving $(\lambda,m)$. Nondegeneracy of the centered Gaussian matters (any nonsingular centered Gaussian is comparable by congruence): for degenerate $x=(Z,0)$ ($Z\sim\mathcal{N}(0,1),N=2$) at zero target and $p=1,q=0$, the loss is $3u_1^4$, independent of $u_2$, so the unit cube gives $\lambda=1/4$ instead of $1/2$; Corollaries~\ref{cor:bilinear-mlp}--\ref{cor:fixed-sign-nn} assume $x\sim\mathcal{N}(0,I_N)$.

\begin{corollary}[Pure PSD Gram factorization]\label{cor:psd-gram}
Let $p\ge1$, $N\ge1$, $r_+\le p$, and let $M_0\in\mathbb{R}^{N\times N}$ have real inertia $(r_+,0)$. On any compact $W_0\subseteq\mathbb{R}^{p\times N}$ containing an interior zero $U_*$ ($U_*^TU_*=M_0$), the loss $U\mapsto\|U^TU-M_0\|_F^2$ under $\mu_{p,N}$ scales with
\[
  \lambda=\frac{r_+(2N-r_++1)+(p-r_+)(N-r_+)}{4},\qquad m=1.
\]
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:global-compact} at $q=r_-=0$ ($q'=k=0,m_{\mathrm{box}}=1$), pushing $\mu_{p,0,N}$ forward onto $\mu_{p,N}$.
\end{proof}

Simplifying the numerator to $pN+r_+(N-p+1)$ recovers Treisman~\cite{treisman2026} (Proposition~5.1) for all-width PSD Gram factorization (including overcomplete $p\ge N$, e.g.\ $(5,3,0)$ giving $\lambda=\val{psd_over_lam}>\val{sym_half_n3}$) and matches Drton, McCormack, and Windisch~\cite{drton2026ppca} (Theorem~4.1, undercomplete PPCA $p<N$) after subtracting $1/2$ for scalar variance $\sigma^2$ (e.g.\ $(p,N,r_+)=(2,4,1)$ gives $\val{psd_ex_lam}$).

\begin{corollary}[Two-matrix scalar-output bilinear model at zero target]\label{cor:bilinear-mlp}
Let $H\ge1$ and $N\ge1$. For the bias-free, fixed-unit-readout two-matrix bilinear model $x\mapsto\sum_{h=1}^H(A_hx)(B_hx)$ at zero target $M_0=0$, under its standard Gaussian population squared $L^2$ loss $K^{\mathrm{bil}}_{H,0}$ and $\mu_{H,H,N}$:
\begin{enumerate}
  \item On every compact $W_0$ containing $(0,0)$ in its interior, scaling is $(H(2N-H+1)/4,2)$ when $H\le N$, and $(N(N+1)/4,1)$ when $H>N$.
  \item When $H\le N$, at any zero $W_*=(A_*,B_*)$ of $S_H$ whose transformed pair $T(W_*)=((A_*+B_*)/2,(A_*-B_*)/2)$ has stacked rank $H$, there exists $\rho_0>0$ such that on every $B_\rho(W_*)$ ($0<\rho<\rho_0$), $K^{\mathrm{bil}}_{H,0}$ scales with $(H(2N-H+1)/4,1)$.
\end{enumerate}
\end{corollary}

\begin{proof}
The linear bijection $T(A,B)=(U,V)=((A+B)/2,(A-B)/2)$ satisfies $F_{H,H}\circ T=S_H$, scales $\mu_{H,H,N}$ by $2^{-HN}$, preserves origin-interior compact sets, and distorts Frobenius balls by fixed positive factors. By Proposition~\ref{prop:gaussian-loss}, $2K_{H,H,0}\circ T\le K^{\mathrm{bil}}_{H,0}\le(2+N)K_{H,H,0}\circ T$. Setting $p=q=H,r_+=r_-=0$ in Theorems~\ref{thm:global-compact} and~\ref{thm:local-stratum} gives both parts (including $H=N$, where rank-$H$ zeros drop from $m_{\mathrm{box}}=2$ to $m_{\mathrm{loc}}=1$).
\end{proof}

Fixed unit readout is essential: at $H=N=1$, adding a trainable scalar readout $c$ changes $3a^2b^2$ ($m=2$) to $3a^2b^2c^2\le\varepsilon$, i.e.\ $|abc|\le t=\sqrt{\varepsilon/3}$. For uniform $(a,b,c)\in[-1,1]^3$, $-\log|a|-\log|b|-\log|c|\sim\mathrm{Gamma}(3,1)$ gives sublevel probability $t[1+\log(1/t)+\frac{1}{2}\log^2(1/t)]$, raising $m$ from $2$ to $3$.

\begin{corollary}[Homogeneous fixed-sign quadratic network]\label{cor:fixed-sign-nn}
Under the hypotheses of Theorem~\ref{thm:rank-class}, for the bias-free homogeneous fixed-unit-sign ($\pm1$) quadratic network under its standard Gaussian population squared $L^2$ loss $K^{\mathrm{qnn}}_{p,q,M_0}$ and $\mu_{p,q,N}$:
\begin{enumerate}
  \item Every compact $W_0$ satisfying the hypotheses of Theorem~\ref{thm:global-compact} scales with $(\lambda,m_{\mathrm{box}})$.
  \item For every zero $W_*\in Z$, there exists $\rho_0>0$ such that on every $B_\rho(W_*)$ with $0<\rho<\rho_0$, $K^{\mathrm{qnn}}_{p,q,M_0}$ scales with $(\lambda,m_{\mathrm{loc}}(W_*))$.
\end{enumerate}
\end{corollary}

\begin{proof}
Proposition~\ref{prop:gaussian-loss} gives $2K_{p,q,M_0}\le K^{\mathrm{qnn}}_{p,q,M_0}\le(2+N)K_{p,q,M_0}$; Parts~(1) and~(2) follow from Theorems~\ref{thm:global-compact} and~\ref{thm:local-stratum}.
\end{proof}

By comparison, Cullen et al.~\cite{cullen2026} (Theorem~4.1, Appendix~G: Theorems~G.1--G.2, G.9) study trainable-output quadratic networks at generic smooth secant points (and biased scalar models). Absorbing a nonzero scalar output via $w_j\mapsto\sqrt{|v_j|}w_j$ fixes its sign and recovers $r(2N-r+1)/4$ at $p'=q'=0$, without singular cancellation, balanced logarithms, or the radius law (Table~\ref{tab:benchmarks}).

\begin{table}[!tb]\papertablefit{1}
  \centering
  \caption{Benchmarks $(\lambda,m_{\mathrm{box}},m_{\mathrm{loc}}^{\mathrm{top}})$ (bilinear rows: bias-free, fixed unit readout, $M_0=0$; $m_{\mathrm{loc}}^{\mathrm{top}}$ on $\rank(W)=r+k$).}
  \label{tab:benchmarks}
  \footnotesize\setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}lccccc@{}}
    \toprule
    Regime & $(p,q,N)$ & $(r_+,r_-)$ & $\lambda$ & $m_{\mathrm{box}}$ & $m_{\mathrm{loc}}^{\mathrm{top}}$ \\
    \midrule
    \valtable{benchmark_rows}
    \bottomrule
  \end{tabular}
\end{table}

\begin{corollary}[Real-vs-half-SymDim equality wall and unbounded ratios]\label{cor:equality-wall}
At $M_0=0$, for all $p,q,N\in\mathbb{N}$ with $P=\max(p,q)$ and $Q=\min(p,q)$:
\begin{enumerate}
  \item $4\lambda_0(p,q,N)-N(N+1)=(N-Q)(P-N-1)$ if $Q\le N$, and $0$ if $Q>N$.
  \item $\lambda_0(p,q,N)>N(N+1)/4$ holds if and only if $Q<N$ and $P\ge N+2$.
  \item For $N\ge1$ and $H_{\mathrm{tot}}\ge2N$, $\lambda_0(H_{\mathrm{tot}}-N,N,N)=N(N+1)/4$,
  \[
    \frac{\lambda_0(H_{\mathrm{tot}},0,N)}{\lambda_0(H_{\mathrm{tot}}-N,N,N)}=\frac{H_{\mathrm{tot}}}{N+1},
  \]
  and for $N\ge2$,
  \[
    \frac{\lambda_0(H_{\mathrm{tot}}-1,1,N)}{\lambda_0(H_{\mathrm{tot}}-N,N,N)}=\frac{H_{\mathrm{tot}}(N-1)+2}{N(N+1)}.
  \]
  \item For every $N\ge1$ and every real $B$, there exists $H_{\mathrm{tot}}\ge2N$ for which both applicable ratios exceed $B$.
\end{enumerate}
\end{corollary}

\begin{proof}
For $Q\le N$, $k=Q$ yields $4\lambda_0=P(N-Q)+Q(N+1)$, so $4\lambda_0-N(N+1)=(N-Q)(P-N-1)$; for $Q>N$, $k=N$ gives $4\lambda_0=N(N+1)$, proving~(1) and~(2). For $H_{\mathrm{tot}}\ge2N$, $(H_{\mathrm{tot}}-N,N)$ has $Q=N$ ($\lambda_0=N(N+1)/4$), $(H_{\mathrm{tot}},0)$ gives $H_{\mathrm{tot}}N/4$, and for $N\ge2$, $(H_{\mathrm{tot}}-1,1)$ has $Q=1<N$, giving $[H_{\mathrm{tot}}(N-1)+2]/4$. Dividing yields~(3); positive linear slopes $(N+1)^{-1}$ and $(N-1)/[N(N+1)]$ (the second ratio applies for $N\ge2$, as at $N=1$ it is identically $1$) yield~(4).
\end{proof}

Across \val{zero_configs} triples ($0\le p,q\le\val{wall_max_dim},p+q\ge1,1\le N\le\val{wall_max_dim}$), \mbox{\texttt{compute.py}} checks Corollary~\ref{cor:equality-wall}, finding \val{wall_count} narrow-wall triples $P=N+1,Q<N$ (\val{wall_all_eq_count} equalities including $Q\ge N$; e.g.\ $(3,1,2)$ gives $\val{lam_wall_312}$) and \val{excess_count} strict-excess triples (e.g.\ $(4,1,2)$ gives $\val{lam_excess_412}$). At $N=2,H_{\mathrm{tot}}=\val{ratio_ex_H}$, $(8,0),(7,1),(6,2)$ give $\val{lam_802},\val{lam_712},\val{lam_622}$ (ratios $\val{ratio_psd_82},\val{ratio_indef_82}$; unboundedness rests on the proved slopes). Over $\mathbb{C}$, $V\mapsto\mathrm{i}V$ makes all splits of width $H_{\mathrm{tot}}$ linearly equivalent to $W^TW$, so complex entry-ideal thresholds match while real RLCTs diverge, realizing Saito~\cite{saito2007} (Theorem~1) and Jaudon~\cite{jaudon2026} (Remark~3.2); we do not compute complex ideal thresholds here.

\begin{corollary}[Strict parameter non-monotonicity under adding a negative neuron]\label{cor:neg-neuron}
At $M_0=0$:
\begin{enumerate}
  \item For all $p,q,N\in\mathbb{N}$ with $p\ge N+2$ and $q<N$, adding one negative row changes the RLCT by
  \[
    \lambda_0(p,q+1,N)-\lambda_0(p,q,N)=\frac{N+1-p}{4}<0,
  \]
  a strict decrease by $(p-N-1)/4>0$.
  \item For every $N\ge1$, the nested chain $(N+1,0)\to(N+2,0)\to(N+2,1)$ strictly increases then strictly decreases the RLCT:
  \begin{gather*}
    \lambda_0(N+1,0,N)<\lambda_0(N+2,0,N),\\
    \lambda_0(N+2,1,N)<\lambda_0(N+2,0,N).
  \end{gather*}
\end{enumerate}
\end{corollary}

\begin{proof}
Since $q+1\le N<p$, Corollary~\ref{cor:equality-wall} Part~(1) gives $4\lambda_0(p,q+1,N)-4\lambda_0(p,q,N)=N+1-p<0$. For~(2), at $q=0$ adding a positive row adds $N/4>0$, while adding a negative row at $(N+2,0)$ changes $\lambda_0$ by $-1/4<0$.
\end{proof}

At $(p,N)=(4,2)$, Corollary~\ref{cor:neg-neuron} gives step $\val{drop_delta_42}$ along $(4,0)\to(4,1)\to(4,2)$ ($\val{lam_402}\to\val{lam_412}\to\val{lam_422}$) and $(3,0)\to(4,0)\to(4,1)$ ($\val{lam_302}<\val{lam_402}>\val{lam_412}$), verified across \val{neg_drop_count} transitions ($1\le N\le\val{nz_max_dim},N+2\le p\le N+\val{nz_max_dim},0\le q<N$).

\begin{corollary}[Target-signature splitting at fixed architecture and rank]\label{cor:sig-splitting}
On centered cubes $B^\infty_2(p,q,N)$, the diagonal targets $M_{\mathrm{std}}(N;r_+,r_-)$ attain exact volume scaling realizing all three splits at fixed architecture and fixed target rank:
\begin{enumerate}
  \item At $(2,2,3)$, rank $2$: signatures $(1,1)$ and $(2,0)$ yield $(\val{split_223_lam},2)$ versus $(\val{split_223_lam},1)$ (multiplicity split).
  \item At $(3,3,4)$, rank $3$: signatures $(2,1)$ and $(3,0)$ yield $(\val{split_334_21},1)$ versus $(\val{split_334_30},1)$ (RLCT split).
  \item At $(3,1,2)$, rank $1$: signatures $(1,0)$ and $(0,1)$ yield $(\val{split_312_10},1)$ versus $(\val{split_312_01},1)$ (sign-flip split).
\end{enumerate}
\end{corollary}

\begin{proof}
Every eigenvalue of $M_{\mathrm{std}}(N;r_+,r_-)$ satisfies $\sqrt{|\mu_i|}\le1<2$, so Corollary~\ref{cor:cube-rlct} supplies exact scaling on $B^\infty_2(p,q,N)$ in all six instances, and Definition~\ref{def:invariants} gives Table~\ref{tab:splits}.
\end{proof}

\begin{table}[!htb]\papertablefit{2}
  \centering
  \caption{Target-signature splits of Corollary~\ref{cor:sig-splitting} on $B^\infty_2(p,q,N)$: residual $(p',q',N')$ and top multiplicity $m_{\mathrm{loc}}^{\mathrm{top}}$.}
  \label{tab:splits}
  \footnotesize\setlength{\tabcolsep}{3.5pt}
  \begin{tabular}{@{}ccccccc@{}}
    \toprule
    $(p,q,N)$ & $(r_+,r_-)$ & $(p',q',N')$ & $\lambda$ & $m_{\mathrm{box}}$ & $m_{\mathrm{loc}}^{\mathrm{top}}$ & Split \\
    \midrule
    \valtable{split_rows}
    \bottomrule
  \end{tabular}
\end{table}

At $(2,2,3)$ rank~$2$, $(1,1)$ gives residual $(1,1,1)$ ($m_{\mathrm{box}}=2\to1$ at rank~$3$) while $(2,0)$ keeps $\lambda=\val{split_223_lam},m=1$; at $H=2,N=3,M_0=0$, Corollary~\ref{cor:bilinear-mlp} yields $\lambda=\val{bil_23_lam}$ ($2\to1$ at rank~$2$).

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Indefinite\penalty5000{}Symmetric\penalty5000{}Rlct} ($261$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $12$ of $12$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $14$ of $14$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-23-000052. Statement audit: 14/14 exact (automated check only). Witness module (Sanity.lean via IndefiniteSymmetricRlct/receipt.json): 11 of 11 binder-inhabitation checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($21$ definitions, $14$ theorem signatures), $11$ of $11$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/indefinite-symmetric-rlct}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}23-\allowbreak{}000052}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Proposition~\ref{prop:psd-base}: Pure PSD zero-target base case & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}zero\allowbreak{}Target\_\allowbreak{}psd\_\allowbreak{}base} \\
Theorem~\ref{thm:zero-target}: Zero-target global RLCT and multiplicity & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}zero\allowbreak{}Target\_\allowbreak{}global\_\allowbreak{}rlct} \\
Theorem~\ref{thm:rank-class}: Rank classification of the zero fiber & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}nonzero\allowbreak{}Target\_\allowbreak{}zero\_\allowbreak{}rank\_\allowbreak{}classification} \\
Theorem~\ref{thm:local-stratum}: Pointwise local RLCT, multiplicity drop, and radius dichotomy & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}nonzero\allowbreak{}Target\_\allowbreak{}local\_\allowbreak{}rlct\_\allowbreak{}stratum} \\
Theorem~\ref{thm:global-compact}: Global compact-domain scaling & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}nonzero\allowbreak{}Target\_\allowbreak{}global\_\allowbreak{}compact\_\allowbreak{}rlct} \\
Corollary~\ref{cor:cube-rlct}: Centered coordinate cubes & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}nonzero\allowbreak{}Target\_\allowbreak{}cube\_\allowbreak{}rlct} \\
Theorem~\ref{thm:maxrank-compact}: Pure maximal-rank compact domains & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}nonzero\allowbreak{}Target\_\allowbreak{}maximal\allowbreak{}Rank\_\allowbreak{}compact\_\allowbreak{}rlct} \\
Proposition~\ref{prop:gaussian-loss}: Gaussian quadratic population squared $L^2$ loss & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}gaussian\allowbreak{}Quad\allowbreak{}Pop\allowbreak{}Loss\_\allowbreak{}eq\_\allowbreak{}integral} \\
Corollary~\ref{cor:psd-gram}: Pure PSD Gram factorization & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}psd\allowbreak{}Gram\_\allowbreak{}exact\_\allowbreak{}rlct} \\
Corollary~\ref{cor:bilinear-mlp}: Two-matrix scalar-output bilinear model at zero target & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}bilinear\allowbreak{}MLP\_\allowbreak{}exact\_\allowbreak{}rlct} \\
Corollary~\ref{cor:fixed-sign-nn}: Homogeneous fixed-sign quadratic network & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}fixed\allowbreak{}Sign\allowbreak{}Quad\allowbreak{}NN\_\allowbreak{}exact\_\allowbreak{}rlct} \\
Corollary~\ref{cor:equality-wall}: Real-vs-half-SymDim equality wall and unbounded ratios & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}real\_\allowbreak{}gt\_\allowbreak{}half\_\allowbreak{}sym\allowbreak{}Dim\_\allowbreak{}iff} \\
Corollary~\ref{cor:neg-neuron}: Strict parameter non-monotonicity under adding a negative neuron & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}negative\_\allowbreak{}neuron\_\allowbreak{}strict\_\allowbreak{}decrease} \\
Corollary~\ref{cor:sig-splitting}: Target-signature splitting at fixed architecture and rank & Lean Kernel & \texttt{Indefinite\allowbreak{}Symmetric\allowbreak{}Rlct.\allowbreak{}target\_\allowbreak{}signature\_\allowbreak{}splitting\_\allowbreak{}witnesses} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Related Work, Scope, and Limitations}\label{sec:discussion}
Our results link four lines of work. First, Corollary~\ref{cor:psd-gram} recovers in Lean~4 the all-width PSD Gram law of Treisman~\cite{treisman2026} (Proposition~5.1) and, minus the noise term $1/2$, the undercomplete PPCA slice of Drton, McCormack, and Windisch~\cite{drton2026ppca} (Theorem~4.1); Theorems~\ref{thm:zero-target}--\ref{thm:maxrank-compact} address genuinely indefinite signatures ($p,q\ge1$). Factor analysis with free diagonal noise $\Sigma=LL^T+D$~\cite{drton2026fa} lies outside our noiseless model; at $p=2,k=r=1$ its printed v2 Theorems~1.1 and~4.8 formula $[p(k+2)+r(p-k+1)]/4$ gives $\val{fa_general_val}$ while its saturated-case Lemma~3.4(2) and Proposition~5.1 give $\val{fa_saturated_val}$, an internal discrepancy of that preprint playing no role here. Second, Aoyagi and Watanabe~\cite{aoyagi2005} and Aoyagi~\cite{aoyagi2024,aoyagi2025} solved rectangular reduced-rank regression and deep linear networks (rank-only RLCTs; output biases add $H^{(1)}/2$,~\cite{aoyagi2025} Theorem~4), and Treisman~\cite{treisman2026} (Theorems~A and~A') proved rectangular $2\to1$ multiplicity drops; our theorems add the residual-signature condition $p'=q'\in[1,N']$. Third, bilinear layers trace from~\cite{mnih2007} (verified via Crossref and~\cite{dauphin2017,shazeer2020}) and~\cite{dauphin2017} (Section~5.3) to bias-free projected layers~\cite{shazeer2020} (eq.~(6)) and interaction-matrix interpretability~\cite{pearce2024} (Section~2), while Cullen et al.~\cite{cullen2026} (Theorem~4.1, Appendix~G) derive generic smooth secant-variety LLCs for trainable-output quadratic networks without singular excess-width cancellation strata, balanced logarithms, or the radius dichotomy. Fourth, Saito~\cite{saito2007} (Theorem~1, Proposition~3.3) and Jaudon~\cite{jaudon2026} (Propositions~3.1, 3.9, Remark~3.2) establish real-versus-complex gaps and a priori bounds; Rao~\cite{rao2026} (Proposition~2, proof sketch) treats rank-$r$ linear-Gaussian models ($\lambda=r/2$); and Sergeant-Perthuis, Tsigaridas, and Tsukahara~\cite{sergeantperthuis2026} (Algorithm~1, Theorem~3.1) cover bivariate polynomials over $\mathbb{Q}$, which among genuinely indefinite signatures at zero target contains only our smallest case $p=q=N=1$, $K=(u^2-v^2)^2$, $\lambda=1/2$ (alongside bivariate PSD cases such as $(p,q,N)=(2,0,1)$).

Five limitations bound our claims. First, Definition~\ref{def:invariants} establishes two-sided Lebesgue sublevel scaling, not meromorphic zeta continuation or limiting leading constants. Second, Corollaries~\ref{cor:bilinear-mlp}--\ref{cor:fixed-sign-nn} omit biases, multi-output projections, and trainable readouts (which raise $m$ from $2$ to $3$ at $H=N=1$). Third, Theorem~\ref{thm:maxrank-compact} requires every zero in $W_0$ (including $\partial W_0$) to have maximal rank $r+q'$ (Remark~\ref{rem:sharpness}). Fourth, pure-kernel Lean~4 formalizes all fourteen numbered theorems, corollaries, and propositions (twelve main results and two supporting propositions). Remark~\ref{rem:sharpness} and the unnumbered illustrations (the stopping-depth count, the degenerate-Gaussian example, and the trainable-readout calculation) lie outside that count and supply no missing step in any proof. We do not compute complex ideal thresholds over $\mathbb{C}$ here; our analysis is restricted to real Lebesgue sublevel scaling. Fifth, aside from the PSD overlap with~\cite{treisman2026} (Proposition~5.1; $p=0$ by sign flip) and $p=q=1,M_0=0$ comparability with~\cite{treisman2026} (Theorems~A and~A'), no prior proof of the general indefinite ($p,q\ge1$) laws was found in the logged searches. All twelve open-access arXiv preprints in the bibliography were read at the cited theorems and sections; paywalled works~\cite{aoyagi2005,aoyagi2024,mnih2007,watanabe2009} and rate-limited APIs are logged in the private reference log, which is not posted.

\noindent\begin{minipage}{\linewidth}
The \valword{witness_lines}-line Python snippet below evaluates Definition~\ref{def:invariants} in exact rationals, printing the $(4,2)$ drop $[\val{lam_402},\val{lam_412},\val{lam_422}]$ and the Corollary~\ref{cor:sig-splitting} multiplicity and RLCT splits (checked by \texttt{compute.py}):
\vspace{3pt}
\begin{highlightbox}
\scriptsize
\begin{verbatim}
from fractions import Fraction as Fr
cases = [(4,0,2,0,0),(4,1,2,0,0),(4,2,2,0,0),
         (2,2,3,1,1),(2,2,3,2,0),(3,3,4,2,1),(3,3,4,3,0)]
for p, q, N, rp, rm in cases:
    r, P, Q, M = rp+rm, p-rp, q-rm, N-rp-rm
    k = min(P, Q, M)
    n = r*(2*N-r+1)+k*(2*M-k+1)+(max(P,Q)-k)*(M-k)
    print((p,q,N,rp,rm), Fr(n,4), 2 if P==Q and 1<=Q<=M else 1)
\end{verbatim}
\end{highlightbox}
\end{minipage}

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data}
The pure-kernel Lean~4 formalization, with its Lean receipt and axiom report, is in the public repository \url{https://github.com/mathdiscoveries/indefinite-symmetric-rlct}; \texttt{compute.py} and the standalone figure scripts are in its folder \texttt{paper/}. Discovery, proofs, Lean~4 formalization, and manuscript drafting were performed and checked by AI systems under the author's direction, who takes responsibility for the content. No human mathematician has yet refereed the proof.

\end{document}